\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=27mm,top=28mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{lmodern,amssymb,mathtools,booktabs,indentfirst,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,
 linktoc=all,pdfauthor={},pdftitle={Disproof of Ringel's conjecture on domestic algebras with a faithful homogeneous tube}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Ext}{Ext}

\newcommand{\ddim}{\underline{\dim}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\xto}[1]{\xrightarrow{\,#1\,}}
\title[Domestic algebras with a faithful homogeneous tube]{Disproof of Ringel's conjecture on domestic algebras with a faithful homogeneous tube}
\date{December 31, 2026}
\begin{document}
\begin{abstract}
We disprove Ringel's conjecture (2002) that every domestic algebra with a faithful homogeneous tube is $1$-domestic.
\end{abstract}
\maketitle
{\color{blue}\tableofcontents}

\section{Introduction}

Let $k$ be an algebraically closed field. The Kronecker quiver already exhibits two ways of counting families of indecomposable modules. Take two parallel arrows from one vertex to another. For $n\geq1$ let their maps on $k^n$ be the identity $I_n$ and a Jordan block $J_n(\lambda)$ with eigenvalue $\lambda\in k$. Varying $\lambda$ gives a family of $2n$-dimensional modules. For fixed $\lambda$ these modules occupy the successive positions in one homogeneous tube, starting with the pair $(1,\lambda)$ at its mouth. Counting only the mouths records this series once, in dimension two. For the structure of the regular components of tame hereditary algebras see Ringel \cite{R84}.

For a finite-dimensional $k$-algebra $A$, a homogeneous tube is a stable component of the Auslander--Reiten quiver of the form $\Z A_\infty/\langle\tau\rangle$, where $\tau$ denotes the Auslander--Reiten translation. Following Ringel \cite[\S1]{R02}, we call its modules \emph{homogeneous} and the unique module at its mouth \emph{primitive homogeneous}. A tube is \emph{faithful} if the intersection of the annihilators of its modules is zero. For a tame algebra, Crawley-Boevey's homogeneity theorem \cite[Theorem D and Corollary E]{CB88} says that in each dimension all but finitely many isomorphism classes of indecomposables are fixed by $\tau$ and lie in homogeneous tubes. For the role of Hoshino's theorem in passing from $\tau$-invariance to tubes see \cite[\S1]{MPS}.

A one-parameter family is given by an $A$-$k[T]$-bimodule $B$ which is free of finite rank over $k[T]$. Its members are $B/B(T-\lambda)$ for $\lambda\in k$. For the bimodules in Ringel's count \cite[\S2]{R02} we use the finite freeness convention stated in \cite[p.~38]{R00}. Write $\mu_A(d)$ for the least number of such families needed to cover all but finitely many isomorphism classes of indecomposables of dimension $d$, and $\pi_A(d)$ for the corresponding number for primitive homogeneous modules. We take $d\geq 1$. Finiteness of all $\mu_A(d)$ defines tameness. The usual domesticity condition is boundedness of $\mu_A$ \cite[\S1]{S97}. Ringel \cite[\S2]{R02} calls $A$ \emph{$p$-domestic} if $p=\max_d\pi_A(d)$ is finite. Since $\pi_A(d)\leq\mu_A(d)$, boundedness of $\mu_A$ suffices for domesticity in his sense.

Recall that an algebra is cycle-finite if no cycle of nonzero nonisomorphisms between indecomposables contains a map in the infinite radical, the intersection of all positive powers of the radical of the module category. A faithful tube is sincere, meaning that every simple occurs as a composition factor of some member. Indeed each primitive idempotent acts nontrivially on some member, and taking its image is exact. Skowro\'nski \cite[Theorem 4.1]{S95} proved that a cycle-finite algebra with a sincere stable tube is tame concealed or tubular. See also \cite[Theorem 3.1]{MPS}. The tubular case has unbounded $\mu_A$ \cite[\S2]{S97}.

In his account of the Beijing lectures of 2000, published in 2002, Ringel asked for a description of the domestic algebras having a faithful homogeneous tube \cite[Problem 7]{R02}. He discussed examples obtained by gluing parts of the preprojective and preinjective components of a tame hereditary algebra. He also gave an example with three zero relations and a family of homogeneous tubes indexed by $k\setminus\{0\}$. Immediately after Problem 7 he conjectured that every such domestic algebra is $1$-domestic.

\begin{theorem}\label{main}
Over every algebraically closed field $k$ there is a basic connected $18$-dimensional algebra $A$ with five simple modules such that $\mu_A$ is bounded and $A$ has a faithful homogeneous tube, but $\pi_A(11)\geq 2$. More precisely, in the order $a,b,c,s,t$ of the simple modules, two one-parameter families of indecomposables have respective composition multiplicity vectors
\[
 (4,4,1,1,1)\qquad\text{and}\qquad (4,3,2,1,1).
\]
All members of the first family are faithful. Within each family the members are pairwise nonisomorphic and all but finitely many are primitive homogeneous.
\end{theorem}

A later result of Jaworska, Malicki and Skowro\'nski \cite[Corollary 1.7]{JMS} gives the same alternatives, tame concealed or tubular, for a tame algebra with a faithful stable tube having no external short paths. Such a path consists of two nonzero nonisomorphisms $X\to Y\to Z$ between indecomposables, with $X,Z$ in the tube and $Y$ outside it. In our example every primitive homogeneous module in the first family admits such a path through a simple module.

The two dimension vectors arise from different finite subquivers of an infinite cyclic covering. The first subquiver contains representatives of every nonzero path class of $A$. A nonzero third extension group bounds the range of indices in the subquivers that enter Skowro\'nski's domesticity criterion. On the remaining finite subquiver the nonnegative zeros of the Tits form lie on three rays. Two of the rays differ by translation, and the third gives the faithful family.

There is a related question about infinite-dimensional modules. A \emph{generic} module is an indecomposable module of infinite $k$-dimension and finite length over its endomorphism ring. This length is its \emph{endolength}. For a domestic string algebra Ringel \cite[\S1, (4)]{R01} showed that comparable annihilators of the generic modules associated with two primitive cyclic words force the words to agree up to rotation and inversion. In the final remark of the same paper, Ringel asked whether a tame algebra is non-domestic precisely when two nonisomorphic generic modules have comparable annihilator ideals. The same two families give a negative answer to this question (Corollary~\ref{generic}).

\section{The algebra and its covering}\label{cover}

We use left modules and let arrows act on column vectors in the direction of the arrows. A path word lists the arrows in traversal order. Thus $\alpha\beta$ denotes the path with matrix $M(\beta)M(\alpha)$ in a representation $M$. Products in the algebra are compositions. Let $A$ be the path algebra on the vertices $a,b,c,s,t$ with arrows
\begin{equation}\label{arrows}
 \alpha\colon a\to b,\quad \beta\colon b\to a,\quad
 \gamma\colon a\to c,\quad \delta\colon c\to a,\quad
 e\colon s\to b,\quad f\colon b\to t,
\end{equation}
modulo the relations
\begin{equation}\label{rels}
\begin{gathered}
 \beta\gamma=\delta\alpha=\delta\gamma=ef=\beta\alpha f=e\beta\alpha=\beta\alpha\beta\alpha=0,\\
 \gamma\delta+\alpha\beta\alpha\beta=0.
\end{gathered}
\end{equation}
For a vertex $x$ write $1_x$ for its trivial path. The dimension vector $\ddim M$ lists $\dim_k 1_xM$ in the order $a,b,c,s,t$ of Theorem~\ref{main}. These entries are the composition multiplicities, since $1_x(-)$ is exact and detects just the simple at $x$.

\begin{lemma}\label{basis}
The five trivial paths, the six arrows and the seven paths
\[
 \alpha f,\quad\alpha\beta,\quad\beta\alpha,\quad e\beta,\quad
 \alpha\beta\alpha,\quad\beta\alpha\beta,\quad\gamma\delta
\]
form a basis of $A$.
\end{lemma}
\begin{proof}
The monomial relations leave five paths of length two, namely $\alpha f,\alpha\beta,\beta\alpha,e\beta,\gamma\delta$. Appending one arrow gives only $\alpha\beta\alpha$ and $\beta\alpha\beta$, and appending another gives only $\alpha\beta\alpha\beta$. Its only possible continuations end in $\beta\alpha\beta\alpha$ or $\beta\gamma$. Both terms in the last relation of \eqref{rels} vanish on extending them by an arrow at either end. Indeed a prefix is $\beta$ or $\delta$, and a suffix is $\alpha$ or $\gamma$. Thus the binomial generates a one-dimensional ideal in the monomial quotient and eliminates $\alpha\beta\alpha\beta$.
\end{proof}

In particular the defining ideal is admissible, since it lies in the square of the arrow ideal and contains its fifth power. The quiver is connected and the quotient by the radical is $k^5$.

Let $R$ be the bound path category with vertices $a_i,b_i,c_i,s_i,t_i$ for $i\in\Z$, arrows
\begin{equation}\label{lifts}
\begin{gathered}
 a_i\xto{\alpha} b_{i-1},\qquad b_i\xto{\beta}a_i,\qquad
 a_i\xto{\gamma}c_{i-2},\qquad c_i\xto{\delta}a_i,\\
 s_i\xto{e}b_i,\qquad b_i\xto{f}t_{i-1},
\end{gathered}
\end{equation}
and all lifts of \eqref{rels}. Each word lifts uniquely from a prescribed lift of its starting vertex. Both terms of the binomial go from $a_i$ to $a_{i-2}$. The shift $i\mapsto i+1$ generates a group $G\simeq\Z$ acting freely with five object orbits. The orbit category $R/G$ is $A$. Indeed, for fixed $x_i$, the path spaces from $x_i$ to all lifts of $y$ sum to the path space from $x$ to $y$ downstairs. The same holds for the relation spaces, since every left and right extension of a relation lifts with common endpoints. This identification respects composition by translating the second lift to start at the end of the first.

The category $R$ is locally bounded by Lemma~\ref{basis} and local finiteness of the quiver. It is triangular and interval-finite, that is, it has no oriented cycles and only finitely many paths between any two vertices. In fact assign heights $2i,2i+1,2i+2,2i+2,2i+1$ to $a_i,b_i,c_i,s_i,t_i$, respectively. Each arrow decreases height, and each bounded height interval contains only finitely many vertices. The action is admissible, since it is free on objects with finitely many orbits. It also acts freely on isomorphism classes of nonzero finite-dimensional indecomposables, since their supports are finite.

A full subcategory is \emph{convex} if it contains every quiver path between its vertices, including paths whose residue class is zero. A $G$-periodic line is a convex subcategory isomorphic to the path category of a linear quiver and stabilized by a nonidentity element of $G$ \cite[\S1]{S97}.

\begin{lemma}\label{ssc}
The category $R$ is strongly simply connected and has no $G$-periodic line.
\end{lemma}
\begin{proof}
For an interval-finite triangular category, strong simple connectedness means that every finite connected convex full subcategory $B$ is simply connected, i.e., its bound quiver has trivial fundamental group for every admissible presentation \cite[\S2]{S97}. Fix such a subcategory $B$. The vertices $a_i,b_i$ form a chain in the quiver with successive segments $a_{i+1}\to b_i\to a_i$. The vertices $s_i,t_i$ are leaves. Whenever $c_i$ has both neighbors in $B$, convexity gives both paths
\[
 a_{i+2}\to c_i\to a_i,\qquad
 a_{i+2}\to b_{i+1}\to a_{i+1}\to b_i\to a_i.
\]
Delete the edge from $a_{i+2}$ to $c_i$ for every such $i$. The remaining graph is connected, since each deleted edge can be replaced by a walk along the second path and the edge at $a_i$. It is a tree, since all vertices off the chain now have degree at most one.

The walks obtained by restoring the deleted edges one at a time generate the fundamental group of the graph, after choosing paths in the tree to a base point. Each is killed in the bound quiver by the corresponding binomial, whose two paths are nonzero by Lemma~\ref{basis}. This holds for every presentation. Indeed, the arrows of \eqref{lifts} have no parallel arrows or longer paths with the same endpoints. For the arrows on the line this follows from the order along the chain, since a detour through $c_i$ skips four edges. The other arrows have a source or target with a unique outgoing or incoming arrow. After identifying the vertices and conjugating a complete set of primitive idempotents, each arrow in another presentation must therefore be a nonzero scalar multiple of the given one. Here the conjugation can be seen directly. If $p_x$ and $1_x$ agree modulo the radical after relabeling, the element $u=\sum_x p_x1_x$ is a unit, since it is congruent to $1$ modulo the radical, and $p_xu=u1_x$. The same pairs of paths are therefore identified by the minimal relations.

Removing all $a_i$ leaves isolated $c_i$ and the three-vertex paths $s_i\to b_i\to t_{i-1}$. A periodic line must consequently contain some $a_i$, hence two $a$-vertices with indices differing by at least two. Convexity forces both paths displayed above for some index, contrary to the underlying graph being a line.
\end{proof}

\section{Convex subcategories of the covering}\label{window}

We use Skowro\'nski's criterion \cite[Theorem 2.6(ii)]{S97}. For a strongly simply connected locally bounded category with an admissible group of automorphisms, the orbit algebra is domestic if and only if the covering category contains no convex hypercritical, pg-critical or tubular subcategory and there are only finitely many orbits of periodic lines. The domesticity condition is independent of the module convention. Dualizing a family over $k[T]$ gives a family on the opposite side, and specialization commutes with this duality by finite freeness.

All three types are connected and have global dimension at most two. For hypercritical algebras this follows from their description as concealed algebras \cite[p.~342]{S97}. For pg-critical and tubular algebras see \cite[Corollary 3.3(ii)]{NS} and \cite[p.~166]{GS}, respectively. We first use this bound to restrict the possible vertices.

\begin{lemma}\label{wide}
If a finite convex full subcategory of $R$ contains $a_i$ and $a_j$ with $j-i\geq 3$, its global dimension is at least three.
\end{lemma}
\begin{proof}
After translation, convexity along the chain and along the two paths through $c_0,c_1$ forces the full subcategory $K$ on
\[
 a_0,a_1,a_2,a_3,\ b_0,b_1,b_2,\ c_0,c_1.
\]
These are exactly the vertices on quiver paths from $a_3$ to $a_0$, so $K$ is convex. Write $P_x=K(x,-)$ for the projective at $x$ and $S_x$ for its simple top. A path from $x$ to $y$ induces a map $P_y\to P_x$ by prefixing that path. With this convention a minimal projective resolution in $K$ is
\begin{equation}\label{resolution}
 0\longrightarrow P_{a_0}
 \xrightarrow{\binom{\delta}{\beta}}
 P_{c_0}\oplus P_{b_0}
 \xrightarrow{(\gamma,\,\alpha\beta\alpha)}
 P_{a_2}\xto{\beta} P_{b_2}\longrightarrow S_{b_2}\longrightarrow0 .
\end{equation}
Indeed, the nontrivial basis paths starting at $b_2$ are $\beta,\beta\alpha,\beta\alpha\beta$. The basis of $P_{a_2}$ is
\[
 1_{a_2},\ \alpha,\ \alpha\beta,\ \alpha\beta\alpha,\ \gamma,\ \gamma\delta.
\]
Prefixing $\beta$ maps the first three onto the radical of $P_{b_2}$ and kills the last three. The two summands mapping to $P_{a_2}$ have bases $(1_{c_0},\delta)$ and $(1_{b_0},\beta)$. Their images are $(\gamma,\gamma\delta)$ and $(\alpha\beta\alpha,-\gamma\delta)$, so the kernel is spanned by $(\delta,\beta)$. Finally $a_0$ is a sink in $K$. All the maps between projectives have radical image. Applying $\operatorname{Hom}_K(-,S_{a_0})$ thus gives $\Ext_K^3(S_{b_2},S_{a_0})\simeq k$.

To see that this group persists in a finite convex full subcategory containing $K$, take a minimal projective resolution of $S_{b_2}$ there. Every projective occurring is based at a vertex reachable from $b_2$, by induction on the projective covers of the successive kernels. A reachable vertex outside $K$ has no path back to $K$ by convexity. Hence restriction to $K$ sends its projective to zero and each projective based in $K$ to the corresponding $P_x$. Restriction is pointwise exact and preserves the Hom complex into $S_{a_0}$, since maps from a vertex projective to this simple are given by its value at that vertex. This proves the assertion.
\end{proof}

Let $W$ be the full subcategory on the following twenty vertices, with all integer indices in the indicated ranges.
\begin{equation}\label{vertices}
\begin{array}{c|ccccc}
 &a_i&b_i&c_i&s_i&t_i\\ \hline
 i &[0,2]&[-1,2]&[-2,2]&[-1,2]&[-2,1]
\end{array}
\end{equation}
It is convex. The arrows leaving it end at $a_{-1}$ or $a_{-2}$. From there the first step reaches a $b$-vertex of index at most $-2$ or a $c$-vertex of index at most $-3$. Subsequent $a$-indices decrease and any reachable $t$-index is at most $-3$. For a convex full subcategory, the quiver is the induced subquiver, since every path between its vertices stays inside. A connected convex full subcategory with all its $a$-indices in $[0,2]$ and at least one $a$-vertex lies in $W$. In fact each of its $b$- and $c$-vertices must be adjacent to an $a$-vertex, and the remaining vertices are leaves adjacent to a $b$-vertex. A connected convex full subcategory without $a$-vertices lies in a translate of $W$ by the description in Lemma~\ref{ssc}. Thus every possible convex subcategory of one of the three types lies in a translate of $W$ by Lemma~\ref{wide}.

\section{The Tits form and domesticity}\label{tits}

For a triangular bound quiver with relation ideal $I$ and arrow ideal $J$ in the path algebra, its Tits form is
\[
 q(x)=\sum_v x_v^2-\sum_{v\to w}x_vx_w+\sum_{v,w}r_{vw}x_vx_w,
 \qquad r_{vw}=\dim_k 1_w\bigl(I/(JI+IJ)\bigr)1_v.
\]
The middle sum counts arrows. For $W$, the lifts of \eqref{rels} with both endpoints in $W$ form a minimal set of relations. Convexity gives generation. No listed monomial contains another listed monomial or either term of the binomial as a proper subword. The term $\gamma\delta$ likewise contains no proper relation. Reading these coefficients in $I/(JI+IJ)$ proves independence.

In the computation of $q$ we denote the real coordinates by the vertex symbols themselves. The arrows are given by \eqref{lifts} with both ends in \eqref{vertices}. The following table gives the contribution of each relation to the last sum, once for each indicated $i$.
\begin{equation}\label{terms}
\begin{array}{ccl@{\qquad}ccl}
\toprule
\text{word}&\text{term}&i&\text{word}&\text{term}&i\\\midrule
\beta\gamma & b_i c_{i-2}&0,1,2 & \delta\alpha & c_i b_{i-1}&0,1,2\\
\delta\gamma & c_i c_{i-2}&0,1,2 & ef&s_i t_{i-1}&-1,0,1,2\\
\beta\alpha f&b_i t_{i-2}&0,1,2&e\beta\alpha&s_i b_{i-1}&0,1,2\\
\beta\alpha\beta\alpha& b_i b_{i-2}&1,2&\gamma\delta+\alpha\beta\alpha\beta&a_2a_0&2\\\bottomrule
\end{array}
\end{equation}
For instance, $\beta\alpha f$ starts at $b_i$ and ends at $t_{i-2}$. The form has twenty arrow terms and twenty-two relation terms.

\begin{lemma}\label{rays}
The Tits form of $W$ is nonnegative on $\R_{\geq 0}^{20}$. Its zero set there consists of three rays.
\end{lemma}
\begin{proof}
The form $q$ is invariant under the permutation $\sigma$ given by
\[
 a_i\leftrightarrow a_{2-i},\qquad b_i\leftrightarrow b_{1-i},\qquad
 c_i\leftrightarrow c_{-i},\qquad s_i\leftrightarrow t_{-i}.
\]
Indeed it reverses the arrows, interchanges the first two and the fifth and sixth relation types in \eqref{terms}, and preserves the others. We may therefore assume $b_0\geq b_1$. Define vectors $r,m$ by the table below, all omitted entries being zero.
\begin{equation}\label{vectors}
\begin{array}{c|rrrrrrrrrr}
 &a_0&a_1&a_2&b_0&b_1&c_{-1}&c_0&s_0&t_{-1}&t_0\\\hline
 r&2&2&0&3&0&1&1&1&1&0\\
 m&1&2&1&2&2&0&1&1&0&1
\end{array}
\end{equation}
We shall separate the two coordinates $b_0,b_1$ by writing
\[
 \rho=\frac{b_0-b_1}{3},\qquad \eta=\frac{b_1}{2},\qquad
 h=x-\rho r-\eta m.
\]
Then $\rho,\eta\geq0$ and $h_{b_0}=h_{b_1}=0$.

Subtract from $q$ the polynomial
\begin{align*}
 D(x)={}&a_2t_{-1}+b_2t_0+c_0(c_{-2}+c_2)+c_{-1}c_1+s_1t_0\\
 &+\tfrac34 a_0b_2+\tfrac7{16}a_2b_{-1}+b_2s_0+\tfrac12s_0t_{-2}.
\end{align*}
Let $P$ be the symmetric matrix defined by $\tfrac12 x\tr P x=q(x)-D(x)$. Write $\partial_r q(x)$ for the coefficient of $t$ in $q(x+tr)$, and similarly for the other directional derivatives. Each term $x_vx_w$ contributes $r_vx_w+r_wx_v$ in direction $r$. Using \eqref{lifts} and \eqref{terms} we obtain
\begin{align*}
 \partial_r q&=a_2+4b_2+2c_{-2}+2c_1+c_2+3s_1+3t_{-2},\\
 \partial_r D&=a_2+\tfrac52 b_2+c_{-2}+c_1+c_2+\tfrac12t_{-2},\\
 \partial_m q&=3b_{-1}+3b_2+2c_{-2}+2c_2+s_1+2s_2+2t_{-2}+t_{-1},\\
 \partial_m D&=\tfrac7{16}b_{-1}+\tfrac{11}4 b_2+c_{-2}+c_2+s_1+\tfrac12t_{-2}+t_{-1}.
\end{align*}
Subtracting gives
\begin{align*}
 x\tr Pr&=\tfrac32 b_2+c_{-2}+c_1+3s_1+\tfrac52t_{-2},\\
 x\tr Pm&=\tfrac{41}{16}b_{-1}+\tfrac14 b_2+c_{-2}+c_2+2s_2+\tfrac32t_{-2}.
\end{align*}
These expressions are nonnegative and vanish at $r$ and $m$. Expanding $h\tr Ph$ now gives
\begin{equation}\label{split}
 q(x)=D(x)+\rho\,x\tr Pr+\eta\,x\tr Pm+\tfrac12 h\tr Ph .
\end{equation}

We compute the last form on the subspace $b_0=b_1=0$, allowing the remaining coordinates to have either sign. On this subspace \eqref{lifts} and \eqref{terms} give
\begin{align*}
 \tfrac12 x\tr P x={}&\sum_{v} x_v^2+a_0a_2-a_0(b_{-1}+c_{-2}+c_0)
       -a_1(c_{-1}+c_1)\\
 &-a_2(b_2+c_0+c_2)+c_0(b_{-1}+b_2)
       -b_{-1}(s_{-1}+t_{-2})\\
 &-b_2(s_2+t_1)+s_{-1}t_{-2}+s_0t_{-1}+s_2t_1+s_0b_{-1}\\
 &-a_2t_{-1}-\tfrac34a_0b_2-\tfrac7{16}a_2b_{-1}-b_2s_0-\tfrac12s_0t_{-2}.
\end{align*}
For example, the terms involving $s_{-1}$ and $t_{-2}$ give
\begin{align*}
 &s_{-1}^2+t_{-2}^2+s_{-1}t_{-2}-b_{-1}(s_{-1}+t_{-2})-\tfrac12 s_0t_{-2}\\
 &\quad=\left(s_{-1}+\tfrac{t_{-2}-b_{-1}}2\right)^2
 +\tfrac34\left(t_{-2}-\tfrac{b_{-1}+s_0}3\right)^2
 -\tfrac14 b_{-1}^2-\tfrac1{12}(b_{-1}+s_0)^2.
\end{align*}
Completing the squares in the same way throughout gives
\begin{align*}
 \tfrac12 x\tr P x={}&
 (c_{-1}-\tfrac12 a_1)^2+(c_1-\tfrac12 a_1)^2+\tfrac12a_1^2+s_1^2+t_0^2\\
 &+\left(s_{-1}+\tfrac{t_{-2}-b_{-1}}2\right)^2
 +\tfrac34\left(t_{-2}-\tfrac{b_{-1}+s_0}3\right)^2\\
 &+\left(s_2+\tfrac{t_1-b_2}2\right)^2+\tfrac34\left(t_1-\tfrac{b_2}3\right)^2\\
 &+(c_{-2}-\tfrac12a_0)^2+(c_2-\tfrac12a_2)^2
 +\left(c_0+\tfrac{b_{-1}+b_2-a_0-a_2}2\right)^2\\
 &+\left(t_{-1}+\tfrac{s_0-a_2}2\right)^2
 +\tfrac23\left(s_0+\tfrac38a_2+\tfrac58 b_{-1}-\tfrac34 b_2\right)^2\\
 &+\tfrac12\left(a_0+\tfrac{a_2-b_{-1}}2-\tfrac{b_2}4\right)^2
 +\tfrac{a_2^2+b_{-1}^2}{32}+\tfrac{b_2^2}{96}.
\end{align*}
If the sum vanishes, the last line gives $a_0=a_2=b_{-1}=b_2=0$. Reading upwards then gives zero for every remaining coordinate. Thus the restriction is positive definite.

All terms in \eqref{split} are now nonnegative. Equality forces $h=0$, and substitution in $D$ gives $D(\rho r+\eta m)=\rho\eta$ from the term $a_2t_{-1}$. Conversely each multiple of $r$ or $m$ with nonnegative coefficient gives equality. Since $\sigma m=m$, the full list of rays is generated by $r,\sigma r,m$.
\end{proof}

\begin{lemma}\label{schur}
Let $Q$ be the symmetric matrix of $2q$, so that $x\tr Qx=2q(x)$. Let $S$ be a set of vertices inducing a connected subquiver of $W$, and $Q_S$ the corresponding principal submatrix. If $Q_S$ is positive semidefinite and has a nonzero nonnegative null vector, then $Q_S$ has corank one.
\end{lemma}
\begin{proof}
Extend the vector by zero. By Lemma~\ref{rays} and reflection we may take it to be $v=r$ or $v=m$ after scaling. Put $T=\{i:v_i>0\}$. Since a zero of a positive semidefinite form is in its kernel,
\begin{equation}\label{contain}
 T\subseteq S\subseteq\{i:(Qv)_i=0\}.
\end{equation}
The kernel of $Q_T$ is spanned by the restriction of $v$. Indeed a second independent kernel vector would give, by small perturbations of $v$ on $T$, infinitely many nonnegative zero rays. Since $v_{s_0}=1$ in both cases, replacing the coordinate vector at $s_0$ by $v$ splits off a zero row and column in $Q_S$. The principal block $H$ on $T\setminus\{s_0\}$ is positive definite. A zero on this block would extend by zero at $s_0$ to a kernel vector of $Q_T$.

We compute the remaining block after eliminating $H$. For a list of possible extra vertices in $S\setminus T$, let $B$ be the block from the rows of $H$ to their columns and $C$ their principal block. For vectors $y,z$ on the two blocks, the substitution $y\mapsto y-H^{-1}Bz$ in the quadratic form with blocks $H,B,B\tr,C$ leaves the diagonal blocks $H$ and $C-B\tr H^{-1}B$. Selecting a subset of the extra vertices takes the corresponding principal submatrix of this last block.

\emph{Case $v=r$.} The expression for $\partial_r q=x\tr Qr$ in Lemma~\ref{rays} leaves $b_{-1},b_1,s_{-1},t_0,s_2,t_1$ as possible extra vertices. The last two are leaves at $b_2$, which is excluded by \eqref{contain}. Use the first four in the order given and order $H$ by $t_{-1},c_{-1},c_0,a_0,a_1,b_0$. The last two columns of $B$ vanish. For its first two columns $B_1,B_2$, the following table gives the solutions of $Hy=B_j$, with the solution columns multiplied by three.
\[
\begin{array}{c|rr|rr}
 & B_1&B_2&3H^{-1}B_1&3H^{-1}B_2\\ \hline
 t_{-1}&0&1&-3&3\\ c_{-1}&0&1&-2&2\\ c_0&1&0&-1&1\\
 a_0&-1&0&-5&2\\ a_1&0&-1&-4&1\\ b_0&0&0&-6&3
\end{array}
\]
To verify the table, double each entry in either of the last two columns and subtract the entries at its neighbors along the five edges
\[
 t_{-1}b_0,\quad c_{-1}a_1,\quad c_0a_0,\quad a_0b_0,\quad a_1b_0.
\]
This is multiplication by $H$, and gives $3B_1$ and $3B_2$, respectively. By \eqref{terms} the pair $b_{-1},b_1$ contributes $+1$ to the off-diagonal entry of $C$. We obtain
\[
 C-B\tr H^{-1}B=
 \begin{pmatrix}2&1&-1&0\\1&2&0&-1\\-1&0&2&0\\0&-1&0&2\end{pmatrix}
 -\frac13\begin{pmatrix}4&-1&0&0\\-1&4&0&0\\0&0&0&0\\0&0&0&0\end{pmatrix}.
\]
The first two vertices cannot both occur, since their block has diagonal $2/3$ and off-diagonal $4/3$. With at most one of them the remaining block is positive definite. In fact eliminating its adjacent leaf, if present, reduces the diagonal $2/3$ to $2/3-1/2=1/6$, and each other leaf has diagonal $2$.

\emph{Case $v=m$.} The expression for $\partial_m q$ leaves $s_{-1},t_1,c_{-1},c_1$. The first two have their neighbors $b_{-1},b_2$ excluded. Take $c_{-1},c_1$ in this order. In the order $t_0,c_0,a_0,a_1,a_2,b_0,b_1$ on the old coordinates, \eqref{lifts} and \eqref{terms} give
\[
 H=\begin{pmatrix}
 2&0&0&0&0&0&-1\\0&2&-1&0&-1&0&0\\0&-1&2&0&1&-1&0\\
 0&0&0&2&0&-1&-1\\0&-1&1&0&2&0&-1\\0&0&-1&-1&0&2&0\\-1&0&0&-1&-1&0&2
 \end{pmatrix},\quad
 B=\begin{pmatrix}0&0\\0&0\\0&0\\-1&-1\\0&0\\0&1\\1&0\end{pmatrix},\quad
 2H^{-1}B=\begin{pmatrix}2&-2\\1&-1\\-1&1\\1&-3\\3&-3\\0&0\\4&-4\end{pmatrix}.
\]
Multiplying the last matrix by $H$ gives $2B$. Hence
\[
 C-B\tr H^{-1}B=
 \begin{pmatrix}2&1\\1&2\end{pmatrix}
 -\frac12\begin{pmatrix}3&-1\\-1&3\end{pmatrix}
 =\frac12\begin{pmatrix}1&3\\3&1\end{pmatrix}.
\]
Again the pair is impossible and each singleton gives a positive entry. Thus in both cases the only zero direction is the one split off at the start.
\end{proof}

\begin{proposition}\label{domestic}
The algebra $A$ is domestic in the sense that $\mu_A$ is bounded.
\end{proposition}
\begin{proof}
Recall that weak nonnegativity and weak positivity mean, respectively, $q(x)\geq0$ and $q(x)>0$ on nonzero vectors of nonnegative integers. Positive semidefiniteness refers to all real vectors.

The convex subcategory $W$ is strongly simply connected by Lemma~\ref{ssc}. Its Tits form is weakly nonnegative by Lemma~\ref{rays}, so it has no hypercritical convex subcategory by \cite[Proposition 2.2]{SP}.

Suppose that a convex full subcategory on a vertex set $S$ in $W$ is pg-critical or tubular. Its Tits matrix is $Q_S$ in the normalization of Lemma~\ref{schur}, since convexity retains all paths, relations and extensions of relations between vertices of $S$. It is connected and inherits strong simple connectedness from $W$ by transitivity of convexity. Both types are representation-infinite by \cite[Proposition 2.4]{SP}. The restricted form cannot be weakly positive, since for strongly simply connected algebras weak positivity implies representation-finiteness \cite[p.~105]{SP}. Thus some nonzero nonnegative integral vector has value at most zero, hence zero by Lemma~\ref{rays}.

In global dimension at most two the Tits form equals the Euler form \cite[p.~104]{SP}. Indeed, in the basis of simple modules $S_i$ the Euler form has coefficients $\sum_{j=0}^2(-1)^j\dim_k\Ext^j(S_i,S_\ell)$ at the ordered pair $(i,\ell)$. The three terms give the Kronecker delta, the negative arrow count and the minimal relation count, respectively. For pg-critical algebras the Euler form is positive semidefinite of radical rank two by \cite[Theorem 4.1(iii)]{NS}. For tubular algebras the same holds by \cite[\S5.1]{R84} and \cite[\S2.2]{G}. Thus $Q_S$ is positive semidefinite of corank two, contradicting Lemma~\ref{schur}.

By Section~\ref{window}, each possible convex subcategory of one of the three types in $R$ would lie in a translate of $W$ and be convex there. Lemma~\ref{ssc} and \cite[Theorem 2.6(ii)]{S97} now give domesticity of $R/G=A$.
\end{proof}

\section{Two families of modules}\label{families}

We use the vectors $m$ and $\sigma r$ of Lemma~\ref{rays}. For a representation $X$ of $R$ of finite support, its push-down $FX$ has space $\bigoplus_i X(x_i)$ at $x$. Each lift of an arrow supplies the block between the corresponding summands. This gives an $A$-module because the terms in each lifted relation have the same endpoints.

For $\lambda\in k$ define representations $M_\lambda,N_\lambda$ of $R$ as follows. In both displays the spaces are coordinate spaces of the given dimensions, $e_j$ is the $j$th standard column in the target, and unlisted spaces and maps are zero. For $M_\lambda$ take
\begin{equation}\label{first}
\begin{gathered}
\begin{array}{c|rrrrrrrr}
 &a_2&b_1&a_1&b_0&a_0&c_0&s_0&t_0\\ \hline
 \dim&1&2&2&2&1&1&1&1
\end{array}\\[3pt]
 a_2\xto{e_1} b_1\xto{I_2} a_1\xto{I_2} b_0\xto{(1,1)} a_0,
 \qquad a_2\xto{1}c_0\xto{-1}a_0,\\
 s_0\xto{e_2}b_0,\qquad b_1\xto{(1,\lambda)}t_0 .
\end{gathered}
\end{equation}
The paths $\gamma\delta$ and $\alpha\beta\alpha\beta$ from $a_2$ to $a_0$ act by $-1$ and $1$. Every lift of one of the seven zero words in \eqref{rels} has a zero arrow map. For $N_\lambda$ take
\begin{equation}\label{second}
\begin{gathered}
\begin{array}{c|rrrrrrr}
 &a_2&b_1&a_1&c_0&c_1&s_1&t_0\\ \hline
 \dim&2&3&2&1&1&1&1
\end{array}\\[3pt]
 a_2\xto{[e_1\ e_2]}b_1\xrightarrow{\left(\begin{smallmatrix}1&0&-1\\0&1&-1\end{smallmatrix}\right)}a_1,
 \qquad a_2\xto{(0,1)}c_0,\\
 s_1\xto{e_3} b_1\xto{(1,0,0)}t_0,\qquad c_1\xto{(-\lambda,1)\tr}a_1 .
\end{gathered}
\end{equation}
Here $ef$ acts by $(1,0,0)e_3=0$. Every other word in \eqref{rels}, including both terms of the binomial, has a zero factor on each lift. The matrices have polynomial entries in $\lambda$, so replacing $\lambda$ by $T$ gives families over $k[T]$. Summing dimensions over the lifts gives
\begin{equation}\label{dims}
 \ddim FM_\lambda=(4,4,1,1,1),\qquad
 \ddim FN_\lambda=(4,3,2,1,1).
\end{equation}

\begin{lemma}\label{faith}
For every $\lambda$, the module $FM_\lambda$ is faithful, whereas $\beta\alpha$ annihilates $FN_\lambda$.
\end{lemma}
\begin{proof}
In \eqref{first} the trivial paths and the arrows act nontrivially. On $\alpha f$ and $e\beta$ the composites starting at $a_2$ and $s_0$ are both $1$. The two length-three paths $\alpha\beta\alpha$ and $\beta\alpha\beta$, starting at $a_2$ and $b_1$, act by $e_1$ and $(1,1)$, respectively. Their subpaths include $\alpha\beta$ and $\beta\alpha$. Finally $\gamma\delta$ acts nontrivially at $a_2$.

To check linear independence, group the basis of Lemma~\ref{basis} by initial and final vertex. Within each group, distinct displacements (final index minus initial index) occupy disjoint matrix blocks. The only groups with more than one member are
\[
\begin{array}{c|l|r}
 \text{endpoints}&\text{paths}&\text{displacements}\\ \hline
 (a,a)&1_a,\ \alpha\beta,\ \gamma\delta&0,-1,-2\\
 (b,b)&1_b,\ \beta\alpha&0,-1\\
 (a,b)&\alpha,\ \alpha\beta\alpha&-1,-2\\
 (b,a)&\beta,\ \beta\alpha\beta&0,-1 .
\end{array}
\]
Thus the eighteen actions are independent. In \eqref{second} the only nonzero lift of $\beta$ ends at $a_1$, where the outgoing $\alpha$ acts by zero.
\end{proof}

\begin{lemma}\label{ind}
The push-downs in each family are indecomposable and pairwise nonisomorphic.
\end{lemma}
\begin{proof}
Consider a homomorphism between push-downs in the same family, with parameters $\lambda$ and $\nu$. Its component of degree $d\in\Z$ consists of all blocks from index $i$ to index $i+d$ at each vertex. Each component separately intertwines the arrow maps. Indeed an arrow of displacement $j$ gives a block equation from $i$ to $i+d+j$ involving only degree $d$. Composition adds degrees.

All positive degrees vanish. In \eqref{first}, a block from $a_0$ to $a_1$ or $a_2$ is zero because $\alpha$ vanishes at $a_0$ and is injective at both targets. The block $b_0\to b_1$ is then zero by commutation with $\beta$, which is the identity at $b_1$. The block $a_1\to a_2$ is zero by commutation with $\alpha$. These exhaust the positive degrees. In \eqref{second} the only possibilities are $a_1\to a_2$ and $c_0\to c_1$. They vanish by injectivity of $\alpha$ at $a_2$ and of $\delta$ at $c_1$, respectively, since the corresponding source maps are zero.

For degree zero in \eqref{first}, the identities give a common matrix on $b_1,a_1,b_0$. The columns $e_1,e_2$ make it diagonal. The row $(1,1)$ makes the diagonal entries equal, say to $u$. The row, the two columns and the arrows through $c_0$ force the scalar $u$ at $a_0,a_2,s_0,c_0$. Comparing the first entry of $(1,\lambda)$ forces the scalar at $t_0$ to be $u$, and the second gives $u\lambda=\nu u$.

For \eqref{second}, the matrix at $b_1$ preserves the two flags
\[
 k e_1\subset k e_1+k e_2,\qquad
 k e_3\subset k e_2+k e_3.
\]
The first comes from the image of $a_2$ and the image of the kernel of $a_2\to c_0$. The second comes from the image of $s_1$ and the kernel of $b_1\to t_0$. Their two planes intersect in $k e_2$, so the matrix is diagonal. It preserves the kernel $k(1,1,1)\tr$ of $b_1\to a_1$, hence is scalar, say $u$. The injections and surjections give the same scalar $u$ at $a_2,s_1,t_0,c_0,a_1$. The second entry of $(-\lambda,1)\tr$ gives $u$ at $c_1$, and the first gives $u\lambda=\nu u$.

For an endomorphism, the degree-zero part is therefore scalar. The strictly negative degrees form an ideal whose cube is zero, since every index lies between $0$ and $2$. The endomorphism ring is local, as its quotient by this nilpotent ideal is $k$. This proves indecomposability. For an isomorphism the degree-zero part must be invertible, by taking degree zero in the two inverse identities. Thus $u\ne0$ and $\lambda=\nu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{basis} and Proposition~\ref{domestic} give the dimension and domesticity of $A$. By Lemma~\ref{ind} each family contains infinitely many isomorphism classes. The homogeneity theorem \cite[Corollary E]{CB88} applies in dimension $11$, so only finitely many parameters in each family give modules outside homogeneous tubes.

In a homogeneous tube write $X_h$ for the module of quasilength $h\geq1$, starting at the mouth $X_1$, and put $X_0=0$. The almost split sequence ending at $X_h$ has first term $X_h$ and middle term $X_{h-1}\oplus X_{h+1}$. Hence
\[
 \ddim X_{h+1}=2\ddim X_h-\ddim X_{h-1},\qquad \ddim X_h=h\ddim X_1
\]
by induction. The coordinate at $s$ in \eqref{dims} is one in both cases, so $h=1$. Any homogeneous member of the first family belongs to a faithful tube by Lemma~\ref{faith}.

Finally, for any parametrizing bimodule $B$, the summand $1_xB$ is finitely generated projective over the principal ideal domain $k[T]$, hence free. Its rank is the dimension at $x$ of every specialization. A single family therefore has a fixed dimension vector. The two vectors in \eqref{dims} are distinct and have the same total dimension. Even after finitely many exceptions are removed, both occur among primitive homogeneous modules. Thus $\pi_A(11)\geq2$. The same lower bound holds for parametrizing bimodules merely finitely generated over $k[T]$, since the torsion of the five vertex summands affects only finitely many specializations.
\end{proof}

\begin{corollary}
Each homogeneous module $X=FM_\lambda$ lies in a tube with an external short path from $X$ to itself.
\end{corollary}
\begin{proof}
No incoming arrow in \eqref{first} has image in the $a_2$ summand and all outgoing arrows kill the $a_0$ summand. Projection onto the former and inclusion of the latter give nonzero maps
\[
 X\longrightarrow S_a\longrightarrow X,
\]
where $S_a$ is the simple at $a$. Every module in the tube of $X$ has dimension divisible by $11$, so $S_a$ lies outside it. The composite is a nonzero square-zero endomorphism of $X$.
\end{proof}

\section{Generic modules and annihilators}

For a tame algebra, boundedness of $\mu_A$ is equivalent to the existence of a fixed finite list of parametrizing bimodules for all dimensions if one allows the specializations $B/B(T-\lambda)^j$, $j\geq1$, with finitely many exceptions in each dimension \cite[p.~2]{F12}. Thus Proposition~\ref{domestic} also gives domesticity in the terminology of \cite[p.~38]{R00}.

\begin{corollary}\label{generic}
The algebra $A$ has only finitely many generic modules up to isomorphism. Two of them have endolength $11$ and strictly comparable annihilator ideals.
\end{corollary}
\begin{proof}
Let $g_A(d)$ count the isomorphism classes of generic $A$-modules of endolength $d$. Crawley-Boevey's formula \cite[Corollary 5.7]{CB91}, applied to $A^{\mathrm{op}}$ in the right module convention of \cite[Theorem 4]{P17}, gives
\[
 \mu_A(n)=\sum_{d\mid n}g_A(d).
\]
Given a finite list of pairwise nonisomorphic generics, take $n$ to be the least common multiple of their endolengths. The size of the list is then at most $\mu_A(n)$, which is uniformly bounded by Proposition~\ref{domestic}.

Let $L=k(z)$ be the rational function field in one indeterminate. Use \eqref{first} and \eqref{second} over $L$ with $\lambda=z$, push down and restrict scalars to $k$. Denote the resulting $A$-modules by $U$ and $V$, respectively. The block argument in Lemma~\ref{faith} gives $\Ann_A U=0$ and $0\ne\beta\alpha\in\Ann_A V$.

Take $X=U$ or $V$ and put $E=\End_A X$. Its maps are $k$-linear. The decomposition by degrees and the vanishing of positive degrees in Lemma~\ref{ind} use only the indicated injections and zero maps, so they apply to $E$. In degree zero each scalar position in the calculation now carries an operator on the $k$-space $L$. For $U$ the columns force a block diagonal operator on $L^2$, and the sum map $(1,1)$ equates its two blocks. For $V$ the two flags force a block diagonal operator on $L^3$, and preservation of $\{(x,x,x):x\in L\}$ equates its three blocks. As in Lemma~\ref{ind}, all diagonal positions carry one operator $u\in\End_k L$. The parameter entry gives
\[
 u(zx)=z u(x)\qquad(x\in L).
\]
Thus $u$ commutes with multiplication by every polynomial in $z$ and with the inverse of multiplication by each nonzero polynomial. It follows that $u(x)=xu(1)$. Conversely all scalar multiplications by elements of $L$ occur.

Hence $E$ contains $L$ and its quotient by the nilpotent ideal of negative degrees is $L$. In particular $E$ is local and $X$ is indecomposable. Every $E$-submodule of $X$ is an $L$-subspace, so $X$ has finite length over $E$. The nilpotent ideal kills every simple factor, which consequently has $L$-dimension one. The endolength equals $\dim_L X=11$. Since $\dim_k L$ is infinite, $U$ and $V$ are generic, and their distinct annihilators distinguish them.
\end{proof}

\par\medskip
\noindent{\small\scshape Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent{\small\textit{Email address:} \href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}

\begin{thebibliography}{MPS12}
\bibitem[CB88]{CB88} W. W. Crawley-Boevey, \emph{On tame algebras and bocses}, Proc. London Math. Soc. (3) \textbf{56} (1988), 451--483.
\bibitem[CB91]{CB91} W. Crawley-Boevey, \emph{Tame algebras and generic modules}, Proc. London Math. Soc. (3) \textbf{63} (1991), 241--265.
\bibitem[F12]{F12} R. Farnsteiner, \emph{Extensions of tame algebras and finite group schemes of domestic representation type}, \href{https://arxiv.org/abs/1205.1624}{arXiv:1205.1624} (2012).
\bibitem[GS03]{GS} C. Geiss and J. Schr\"oer, \emph{Varieties of modules over tubular algebras}, Colloq. Math. \textbf{95} (2003), 163--183.
\bibitem[G19]{G} L. Gregory, \emph{Decidability of theories of modules over tubular algebras}, \href{https://arxiv.org/abs/1603.03284v2}{arXiv:1603.03284v2} (2019).
\bibitem[JMS11]{JMS} A. Jaworska, P. Malicki and A. Skowro\'nski, \emph{On Auslander--Reiten components of algebras without external short paths}, \href{https://arxiv.org/abs/1112.0852}{arXiv:1112.0852} (2011).
\bibitem[MPS12]{MPS} P. Malicki, J. A. de la Pe\~na and A. Skowro\'nski, \emph{Cycle-finite module categories}, \href{https://arxiv.org/abs/1203.3397}{arXiv:1203.3397} (2012).
\bibitem[NS97]{NS} R. N\"orenberg and A. Skowro\'nski, \emph{Tame minimal non-polynomial growth simply connected algebras}, Colloq. Math. \textbf{73} (1997), 301--330.
\bibitem[P17]{P17} S. F. Peacock, \emph{Separable equivalence, complexity and representation type}, J. Algebra \textbf{490} (2017), 219--240.
\bibitem[R84]{R84} C. M. Ringel, \emph{Tame algebras and integral quadratic forms}, Lecture Notes in Math., vol.~1099, Springer, Berlin, 1984.
\bibitem[R00]{R00} C. M. Ringel, \emph{Infinite length modules. Some examples as introduction}, in \emph{Infinite Length Modules} (H. Krause and C. M. Ringel, eds.), Trends in Mathematics, Birkh\"auser, Basel, 2000, 1--73.
\bibitem[R01]{R01} C. M. Ringel, \emph{On generic modules for string algebras}, Bol. Soc. Mat. Mexicana (3) \textbf{7} (2001), 85--97.
\bibitem[R02]{R02} C. M. Ringel, \emph{Combinatorial representation theory: history and future}, in \emph{Representations of Algebras}, Vol.~I (D. Happel and Y. B. Zhang, eds.), BNU Press, Beijing, 2002, 122--144.
\bibitem[S95]{S95} A. Skowro\'nski, \emph{Cycle-finite algebras}, J. Pure Appl. Algebra \textbf{103} (1995), 105--116.
\bibitem[S97a]{SP} A. Skowro\'nski, \emph{Simply connected algebras of polynomial growth}, Compos. Math. \textbf{109} (1997), 99--133.
\bibitem[S97b]{S97} A. Skowro\'nski, \emph{Tame algebras with strongly simply connected Galois coverings}, Colloq. Math. \textbf{72} (1997), 335--351.
\end{thebibliography}
\end{document}